\documentclass[11pt]{article}
\usepackage{amsmath,amssymb}
\usepackage[margin=26mm]{geometry}
\usepackage[hidelinks]{hyperref}
\title{The Homotopy Types of Finite Subset Spaces of Spheres Away from Small Primes}
\author{requirebuzz}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Let \(d\ge2\) and \(n\ge3\). After inverting \(n!\), the space of
nonempty subsets of \(S^d\) of cardinality at most \(n\) is a wedge of
spheres of dimensions \((n-1)d\) and \(nd\) when \(d\) is even, and a
sphere of dimension \(\lceil n/2\rceil(d+1)-1\) when \(d\) is odd, with
the spheres localized over the same ring. In particular, these
descriptions hold at every prime \(p>n\). We use the known rational
ranks of Euclidean configuration spaces, determine the requisite unit
differentials over \(\mathbb Z[1/n!]\), and produce the top spherical
class by desuspension.
\end{abstract}
\section*{The filtration and its relative groups}
Write \(R=\mathbb Z[1/n!]\), fix \(\infty\in S^d\), and let
\(E_m=\exp_mS^d\) be the space obtained from \((S^d)^m\) by forgetting
order and repetitions. Let \(B_k\) consist of configurations containing
\(\infty\) and at most \(k\) other points; let \(U_k=E_k/B_{k-1}\)
for \(k\ge1\), and \(B_0=U_0=*\). These are CW pairs. Indeed the
quotient equivalence on a finite product of the simplicial sphere
\(\Delta[d]/\partial\Delta[d]\) is the degreewise equivalence given by
equal supports; realization commutes with these finite products and
quotients. The inclusions in question are realized simplicial
inclusions. This also shows that \(E_m\) is simply connected when
\(d\ge2\), since the simplicial sphere, and hence each of its
finite subset quotients, has one vertex and no nondegenerate edge.

For \(Y=B\) or \(U\), the quotient \(Y_k/Y_{k-1}\) is
\(C_k(\mathbb R^d)^+\), the one-point compactification of the unordered
configuration space; the complementary open set is the stratum of
\(k\) distinct finite points. Compare Mostovoy \cite[Lemma 4]{most}.
Write \(D_k=H_*(Y_k,Y_{k-1};R)\) for \(k\ge1\).
Poincar\'e duality identifies \(D_k\) with the cohomology of \(C_k\)
in complementary degree \(kd-*\), with coefficients in its orientation
local system. Pullback to the ordered configuration space \(F_k\)
realizes this cohomology as the \(\operatorname{sgn}^d\) summand,
since \(k!\) is invertible. The cohomology of \(F_k\) is free over
\(\mathbb Z\): the bundle forgetting the last point has punctured
Euclidean space as fiber, and the direction classes
\(\alpha_{ik}\) and the unit restrict to its cohomology basis, so
Leray--Hirsch applies inductively. The sign summands are free over
\(R\) and have the rational ranks of Mostovoy's Theorem 8.
Consequently, each of the following listed degrees has rank one
and no other degree occurs:
\[
\begin{array}{c|c}
 d\ \mathrm{even} & kd,\quad (k-1)d+1\ (k\ge2)\\
 d\ \mathrm{odd},\ k=2r & r(d+1)\\
 d\ \mathrm{odd},\ k=2r+1 & r(d+1)+d .
\end{array}
\]
For \(k=1\) this follows directly from the sphere.

\section*{Unit differentials}
Union multiplies the filtrations, with the collapsed point absorbing
in \(U\), and gives a graded-commutative product on the relative
groups whenever the sum of filtration indices is at most \(n\).
The first differential \(\partial:D_k\to D_{k-1}\) is a
derivation by the boundary formula for relative cross products.
Let \(u\in D_1\) be the sphere class of degree \(d\). In
\(S^d\times S^d\), the cycle given by the diagonal minus both
coordinate spheres bounds: each projection has degree zero on
the sum. The diagonal and the coordinate spheres lie in the inverse
image of the preceding filtration; thus this cycle bounds a chain
giving a relative class \(v\in D_2\) of degree \(d+1\).
Under the support map to \(U\) the coordinate spheres collapse
and the diagonal maps with degree one to \(U_1\).
For \(B\), adjoin \(\infty\) to each support; all three components
have degree one in \(B_1\). Hence
\(\partial v=\epsilon u\), where \(\epsilon=1\) in \(U\) and
\(\epsilon=-1\) in \(B\). Since both involved relative groups have
rank one, \(v\) generates its group.

For even \(d\), the class \(u^k\) generates the top group of \(D_k\):
the ordered-to-unordered configuration map has oriented degree \(k!\).
The identity \(\partial(vu^{k-2})=\epsilon u^{k-1}\) shows
that the secondary class in each row maps isomorphically to the
top class in the preceding row.

For odd \(d\), the two-point class \(v\) pulls back in cohomological
duality to a unit multiple of \(\alpha_{12}\), by the degree-two
transfer and the sign of reversal of directions. The class \(u\)
dually pulls back to the unit. For \(k=2r\), the pullback of the
Poincar\'e dual of \(v^r\) is the sum over allocations of the ordered
labels into \(r\) ordered blocks of size two, unordered inside each
block. Each summand is the product of the block direction classes
times a unit and an orientation sign. For \(k=2r+1\), the same holds
for \(uv^r\) with an additional fixed-position singleton block.
To see the formula, restrict the two-point product configurations
to where blocks are pairwise disjoint, so union is a finite
cover of the top stratum. Pulling back along \(F_k\) splits this
cover into copies indexed by the allocations; collisions already
lie in lower filtration. In the coordinates sorted within each
block, the orientation sign is the sign of the permutation of
the labels, since \(d\) is odd.

Test this sum on the product of \(r\) small direction spheres:
fix labels \(1,3,\ldots,2r-1\) at widely separated centers and
let each partner move on its own small sphere, fixing the
singleton, if any, outside the balls. Directions for points in
different balls lie in a hemisphere, so only the allocations
with pairs \(\{1,2\},\ldots,\{2r-1,2r\}\) contribute. Their \(r!\)
contributions have the same sign because interchange of whole
pairs is even and \(d-1\) is even. Their sum is a unit in \(R\).
Since the relevant relative group is free of rank one, this proves
that \(v^r\) and \(uv^r\) generate their groups. Now \(u^2=0\)
because \(u\) is odd and 2 is invertible, and \(v\) is even. Thus
\(\partial(v^r)=\epsilon ruv^{r-1}\) and
\(\partial(uv^r)=0\), with \(r\) a unit in the nonzero cases.

\newpage
\section*{From the relative groups to homotopy types}
After the first differential, the reduced filtration homology
for \(Y_m\) has only one surviving term in degree \(md\) for
even \(d\). For odd \(d\) it has no term for even \(m\), or one
term in degree \(r(d+1)+d\) for \(m=2r+1\). Thus there are no
higher differentials or extension ambiguities. The cofibration
\(B_{n-1}\to E_n\to U_n\) and its homology sequence give exactly
the ranks and degrees in the abstract: for even \(d\) the two
surviving degrees differ by \(d\ge2\), and for odd \(d\) only one
of the two end spaces contributes.

Localize the simply connected space over \(R\). In the odd case,
the homological connectivity, the Hurewicz theorem, and the
homological Whitehead theorem give a localized sphere. In the even
case put \(a=(n-1)d,\ b=nd\). The localized space is
\((a-1)\)-connected, and a map from \(S^a\) represents the lower
generator. The support quotient \((S^d)^n\to E_n\) induces
multiplication by \(n!\) on the top group: the top classes identify
with the relative top classes and the map on the open stratum
is an oriented \(n!\)-sheeted cover. The standard one-suspension
splitting of a product into smash terms therefore gives a map
\(S^{b+1}\to \Sigma (E_n)_R\) representing a generator over \(R\).
Since \(b\le2a-1\), Freudenthal implies that this map desuspends
to \(S^b\to (E_n)_R\). Wedging the two maps and localizing the
source gives an \(R\)-homology equivalence of simply connected
\(R\)-local spaces, hence a homotopy equivalence. Localizing
further at any \(p>n\) gives the prime-local statement. The
condition \(n\ge3\) is essential to this argument; for instance
\(\exp_2 S^2=\mathbb{CP}^2\), which does not split at odd primes.

\noindent AI tools used: ChatGPT
\end{document}